\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\title{Prescribed Capitulation Kernels in a Fixed CM Iwasawa Tower}
\author{requirebuzz}\date{}
\begin{document}\maketitle
\begin{abstract}
For every $k\ge2$ we construct an explicit CM extension with Galois group $\mathbf Z_3^k\rtimes\mathbf Z_3$ over $\mathbf Q(\zeta_3)$. The eventual capitulation kernel of the minus part of the ordinary $3$-class group vanishes at every standard power layer. In the same fixed extension, every finite abelian $3$-group on at most $k-1$ generators occurs as the entire minus capitulation kernel of arbitrarily deep Galois intermediate fields. A local inertia quotient gives the kernel at every intermediate field and the least degree of a field killing a given capitulating class.
\end{abstract}
\section{The tower}
Choose distinct primes $\ell_1,\ldots,\ell_k$ congruent to $4$ or $7\pmod9$. Put $F=\mathbf Q(\zeta_3)$ and $K=\mathbf Q(\mu_{3^\infty})$. In the Eisenstein integers choose $\ell_i=\pi_i\bar\pi_i$, put $\alpha_i=\pi_i/\bar\pi_i$, and with compatible roots set
\[
 L=K(\alpha_i^{1/3^a}:1\le i\le k,\ a\ge1).
\]
The valuation above $\pi_i$ of $\alpha_i$ is one, while all other radicands have valuation zero. These normalized valuations remain unchanged on the unramified cyclotomic tower at these primes. Thus the radicands are independent modulo $3^a$th powers at each level. Kummer theory gives $H=\operatorname{Gal}(L/K)=\prod_i H_i$, where $H_i=\mathbf Z_3e_i$ acts on the roots of $\alpha_i$ through the compatible roots of unity and fixes the other roots. It is the inertia at $\pi_i$ and $\bar\pi_i$: those roots have valuation forcing total ramification, while the prime-to-residue-characteristic roots of units give unramified extensions. There are no other possible ramified primes away from 3. The condition $v_3(\ell_i-1)=1$ makes the primes of $F$ above $\ell_i$ inert in every finite layer of $K/F$.
The lift of $\Gamma=\operatorname{Gal}(K/F)$ fixing all the chosen roots is well defined by the Kummer monomial basis. Hence $G=\operatorname{Gal}(L/F)=H\rtimes\Gamma$, with scalar conjugation by the cyclotomic character $\chi$. Complex conjugation $c$ inverts both the roots of unity and the roots of $\alpha_i$ (which have absolute value one); it commutes with $G$. Thus each finite intermediate field over $F$ is CM. The group $G$ is torsion-free and powerful, hence uniform, and $G^{3^n}=3^nH\rtimes\Gamma^{3^n}$ by the scalar power formula.

\section{Capitulation and inertia}
For open $V\subset G$ set $E=L^V$, $U=V\cap H$, and $A_E^-=\operatorname{Cl}(E)[3^\infty]^-$, with the superscript denoting the minus eigenspace for $c$. Let $\mathcal K_V^-$ be the subgroup of classes becoming principal at some finite intermediate extension inside $L$.
\begin{theorem}\label{main}
For each $V$ as above,
\[
 \mathcal K_V^-\simeq
 \operatorname{Hom}_{\rm cts}\!\left(U\big/\sum_i(U\cap H_i),
                          \mu_{3^\infty}\right).
\]
For open $V'\subset V$, extension of ideals corresponds to restriction to $U'=V'\cap H$. In particular the kernel of $A_E^-\to A_{L^{V'}}^-$ is the character group of
\[
 U\big/\left(U'+\sum_i(U\cap H_i)\right).
\]
No normality assumption on $V$ or $V'$ is needed.
\end{theorem}
\begin{proof}
A capitulating ideal $\mathfrak a$ with extension $(z)$ defines the cocycle $v\mapsto v(z)/z$ with values in the direct limit of unit groups. Changing the generator changes it by a coboundary, and a zero class allows the generator to be made $V$-fixed by multiplication by a unit. This proves injectivity, as extension is injective on fractional ideals. The construction commutes with extension of ideals.

On the $3$-primary minus part one can use $\mu_{3^\infty}$ as coefficients. For any CM unit $u$, $u/c(u)$ has absolute value one at every embedding and is therefore a root of unity. The minus projector on the unit group localized at 3 thus has image precisely $\mu_{3^\infty}$. Localization commutes with continuous cochains because their images in discrete modules are finite and denominators can be cleared uniformly. The original $3$-primary classes are unchanged. Now $V/U$ is procyclic. For a lift $s$ of its generator, $\chi(s)-1$ is nonzero and maps the divisible group $\mu_{3^\infty}$ onto itself, so $H^1(V/U,\mu_{3^\infty})=0$. Also $H^2(V/U,\mu_{3^\infty})=0$ by cohomological dimension one. Inflation--restriction identifies $H^1(V,\mu_{3^\infty})$ with the characters of $U$: all characters are invariant because conjugation and the action on the target have the same scalar.

A character coming from an ideal vanishes on $U\cap H_i$. To see this directly replace $z$ by $z/c(z)$, representing twice the original minus class; its cocycle lies in roots of unity, and restriction to $U$ has $3$-power image. At a prime over $\pi_i$, one may divide the generator by a power of a lower local uniformizer to make it a local unit: its valuation is divisible by the ramification index because its ideal was extended. This does not change its inertia cocycle. That cocycle reduces to one, and reduction is injective on $3$-power roots of unity away from 3. Thus it is trivial on $U\cap H_i$, and two is invertible on the original $3$-primary group.

Conversely, let $\psi$ be a character of $U$ trivial on its axis intersections. Extend it to $H$ using divisibility of $\mu_{3^\infty}$ in a Smith basis for the lattice $U\subset H$. The extension is $u\mapsto u(z_0)/z_0$ for a finite monomial $z_0=\prod_i\alpha_i^{b_i/3^a}$. As $s(z_0)/z_0$ is a $3$-power root of unity, multiplication by a suitable such root yields $s(z)=z$. The $V$-cocycle then restricts to $\psi$. The ideal $(z)$ is invariant and supported only at the primes over the $\ell_i$. At each such prime its inertia in $V$ is $U\cap H_i$ and fixes $z$. In a finite Galois layer over $E$ containing $z$, its valuation is therefore divisible by the ramification index by passage to the inertia-fixed local field. Consequently $(z)$ descends to an ideal $\mathfrak a$ of $E$. The identity $c(z)=z^{-1}$ and the fact that some $3$-power of $z$ lies in $E$ put $[\mathfrak a]$ in $A_E^-$. This realizes $\psi$. The extension and kernel statements follow by restriction.
\end{proof}

\section{Sharp realization and killing degree}
\begin{corollary}
The groups $\mathcal K_V^-$ have at most $k-1$ generators and vanish at standard power layers. Every finite abelian $3$-group on at most $k-1$ generators occurs in Galois intermediate fields above arbitrarily deep standard layers.
\end{corollary}
\begin{proof}
The sum of the axis intersections has full rank. Each intersection individually is primitive in $U$ because it is the intersection with a $\mathbf Q_3$-line. Killing one such primitive vector gives the upper bound on generators. At a standard layer $U=3^nH$, the intersections generate $U$.
For exponents $0\le a_1\le\cdots\le a_{k-1}=a$, take the lattice with basis
\[
 e_i+3^{a-a_i}e_k \ (1\le i<k),\qquad 3^a e_k.
\]
Its intersections with the first $k-1$ axes are generated by $3^{a_i}e_i$ and the last by $3^ae_k$. In the displayed basis these relations kill the last vector and $3^{a_i}$ times each corresponding basis vector. The quotient is the desired group, as is its character group up to isomorphism. Scaling the lattice by $3^n$ leaves the quotient unchanged. For large $t$, the subgroup $3^nU\rtimes\Gamma^{3^t}$ is normal because $(1-\chi(\Gamma^{3^t}))H\subseteq3^nU$, and its field can contain any prescribed standard layer. For $k=2$ one may take $\ell_1=7$ and $\ell_2=13$, with $\pi_1=3+\zeta_3$ and $\pi_2=4+\zeta_3$.
\end{proof}
If a capitulating class has order $3^b$, its least killing degree is $3^b$. The norm of an extended principal class gives the lower bound. For the upper bound, the subgroup generated by $s$ and the kernel of its character in $U$ has index $3^b$, and restriction to it is zero. The scalar power formula also gives $V^{3^j}\cap H=3^jU$; the character vanishes there exactly for $j\ge b$. Thus the least relative power layer killing the class is layer $b$.

\medskip
\noindent AI tools used: ChatGPT
\end{document}